\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[letterpaper,textwidth=6.32in,textheight=8.92in,centering,headheight=15pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,booktabs,array,enumitem}
\usepackage[svgnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
 pdfauthor={Yihan Zhu},pdftitle={The sharp Mertens bound for curves over finite fields}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=4pt,label=\textup{(\roman*)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{main}{Main theorem}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\M}{\mathcal M}

\newcommand{\ext}{F_{g,q}}
\newcommand{\Pt}{P_*}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\smalltable}{\small\renewcommand{\arraystretch}{1.12}}
\allowdisplaybreaks[1]
\begin{document}
\title[The sharp Mertens bound for curves]{The sharp Mertens bound for curves\\ over finite fields}
\author{Yihan Zhu}
\date{}
\begin{abstract}
For a curve of genus $g\ge1$ over a finite field, we show that the normalized
summatory M\"obius function has absolute limsup at least one. Under independence
of the Frobenius angles, we determine the unique polynomial giving equality
and bound the gap above one for all other polynomials. A valuation argument
classifies equality without independence when the Newton slopes lie in
$\{0,\frac12,1\}$ and excludes every two-slope polygon in genus at least two.
This gives spectral classifications in genera two and three. For a
nonsupersingular curve the number of constant extension degrees giving
equality is bounded in terms of the genus alone. It is at most one
when $g\ge2$ and all slopes belong to $\{0,\frac12,1\}$.
In the supersingular case a finite coefficient test gives the density of sharp
extension degrees and an explicit list through genus four. We give families
in every genus and exhibit nonsupersingular examples in genera nine and eleven
over the field of two elements.
\end{abstract}
\maketitle

\section{The question and the results}\label{intro}

Let $C$ be a smooth projective geometrically connected curve of genus $g\ge1$
over $\F_q$, where $q=p^a$. A squarefree effective divisor with $k$ closed
points has M\"obius value $(-1)^k$, including $\mu(0)=1$. All other effective
divisors have value zero. Put
\[
 M_C(X)=\sum_{0\le\deg D<X}\mu(D),\qquad
 \M(C)=\limsup_{X\to\infty}\frac{|M_C(X)|}{q^{X/2}}
 \quad(X\in\Z_{\ge1}).
\]
Call $C$ \emph{sharp} if $\M(C)\le1$. Which curves are sharp?
Humphries asked this question in \cite[Question~1.2]{thesis}, classified
the elliptic case in every characteristic \cite[Theorem~2.1]{elliptic}
and proved a density-zero theorem for sharp hyperelliptic curves
\cite[Theorem~1.4]{humphries}. That theorem uses monic squarefree models
of degree $2g+1$ over $\F_{Q^n}$ as $n\to\infty$, with $g$ and the
odd prime power $Q$ fixed. A density theorem leaves open both existence in each genus
and the identification of individual curves. We allow characteristic two throughout.

Write $s=\sqrt q$, $t=s^{-1}$ and $d=2g$. The Frobenius characteristic
polynomial $F$ and normalized numerator $P$ are
\[
 F(X)=\prod_{i=1}^d(X-\alpha_i),\qquad
 P(z)=\prod_{i=1}^d(1-\beta_i z)=\sum_{k=0}^d p_kz^k,\qquad \beta_i=\alpha_i/s .
\]
By the Weil theorem for curves, $F\in\Z[X]$, $|\beta_i|=1$ and
$p_k=p_{d-k}$, with $p_0=1$. The Newton slopes are
$\lambda_i=v_p(\alpha_i)/a$ for a fixed extension of $v_p(p)=1$.
Slopes occur in pairs $\lambda,1-\lambda$. The multiplicity $r$ of 0 is the
$p$-rank. A curve is supersingular if every slope is $1/2$.
We say that \emph{LI} holds if one can choose one angle $\theta_j$ from each
conjugate pair of normalized roots so that $1,\theta_1/(2\pi),\ldots,
\theta_g/(2\pi)$ are linearly independent over $\Q$.

For $m\ge1$ put $C_m=C\times_{\F_q}\F_{q^m}$. Replacing $C$ by $C_m$
raises each phase to its $m$th power and changes the normalization from
$s$ to $s^m$. The two operations have very different effects on sharpness.

\begin{main}
Every curve as above satisfies $\M(C)\ge1$. If it is nonsupersingular
the size of $\{m\ge1:\M(C_m)=1\}$ is bounded in terms of $g$ alone.
For the following assertions assume $g\ge2$ and put
\begin{equation}\label{Fstar}
 \ext(X)=X^{2g}-X^{2g-1}-q^{g-1}X+q^g .
\end{equation}
\begin{enumerate}
\item If $F=\ext$ then $C$ is sharp. Under LI every other $F$ satisfies
\[
 \M(C)\ \ge\ \left(1+\frac{1}{4(1+q^{-1/2})^2q^g}\right)^{1/2}.
\]
\item Suppose all slopes are in $\{0,\frac12,1\}$. Then $C$ is sharp
exactly when $F=\ext$ or when $C$ is supersingular and passes the block
test of Theorem~\ref{blocks}. In the nonsupersingular case at most one
positive integer $m$ gives a sharp curve over $\F_{q^m}$.
\item If there are precisely two distinct slopes, then $\M(C)>1$.
\end{enumerate}
\end{main}

The proof starts by placing the coefficient $1$ just before a long gap of
zeros in a linear recurrence. A return to this coefficient gives the lower
bound. Reflection of the gap controls the entire polynomial when the phases
vary independently. With dependent phases, a derivative in a direction
determined by the Newton slopes still has to vanish. We exploit that equation
by summing residues in slope groups before estimating their valuations.

Theorems~\ref{surface} and \ref{three} describe the lists in genera two and
three. Theorem~\ref{four} treats the supersingular part of genus four.
These are tests on existing curves. Realization by an abelian variety and
realization by a Jacobian are separate questions. We give the full Jacobian
answer in genus two and the supersingular answer in genus three in
characteristic two. Section~\ref{models} gives individual examples in higher
genus. The classification remains open for some other mixed polygons.

\section{The coefficient at the return time}\label{analytic}

The zeta function is $Z_C(u)=P(su)/((1-u)(1-qu))$. The Euler product for
$1/Z_C$ and summation over degrees less than $X$ give
\begin{equation}\label{series}
 \sum_{n\ge0} M_C(n+1)u^n=\frac{1-qu}{P(su)},\qquad
 \sum_{n\ge0}f_nz^n=\frac{t-z}{P(z)},\quad
 f_n=\frac{M_C(n+1)}{s^{n+1}} .
\end{equation}
See Cha \cite{cha} for the explicit formula and the role of multiplicities.
Our starting point also applies to any real reciprocal $P$ with
$p_0=p_d=1$, $P(t)\ne0$, $d\ge2$ and $0<t<1$. Put $L=d-1$ and set
\begin{equation}\label{initial}
 a_0=1,\qquad a_1=\dots=a_{L-1}=0,\qquad a_{L+n}=f_n\quad(n\ge0).
\end{equation}
Thus $a_L=t$. Comparing coefficients at $n+1$ in \eqref{series}, with $p_k=p_{d-k}$, gives
\begin{equation}\label{rec}
 \sum_{k=0}^d p_k a_{n+k}=0\qquad(n\ge0).
\end{equation}
At $n=0$ the term $p_0a_0$ cancels the numerator coefficient $-1$.
The gap is empty if $L=1$.

For curves the noncancellation condition $P(t)\ne0$ follows directly
from Riemann--Roch. Indeed let $A_n$ count effective divisors of degree
$n$, with $A_n=0$ for $n<0$, and let $h$ be the degree-zero class number.
There is a divisor of degree one since the Weil estimate gives points over
degrees $2g$ and $2g+1$. Indeed $q^g\ge 2g$ for $g\ge1$, so the
lower estimate is positive in both degrees. Choose a divisor of degree
one to identify each set of degree-$n$ classes
with the degree-zero class group. Every degree-$g$ class contains an
effective divisor, so this group is finite. Each class represented by $D$
contains $(q^{\ell(D)}-1)/(q-1)$ effective divisors. Summing the
dimension formula over the involution $D\mapsto K-D$ gives
\[
 (q-1)A_{2g-2-n}+h=q^{g-1-n}\bigl((q-1)A_n+h\bigr).
\]
It follows by subtraction that
$c_n=A_n-(q+1)A_{n-1}+q A_{n-2}$ satisfies $c_{2g-n}=q^{g-n}c_n$
for all integers $n$. In particular $c_n=0$ for $n>2g$, and
$P(su)=\sum_{n=0}^{2g}c_nu^n$ is the zeta numerator.
Telescoping and the preceding formula for $n=-2,-1$ give
\[
 P(s)=A_{2g}-q A_{2g-1}=h,\qquad P(t)=q^{-g}h>0.
\]

\begin{theorem}\label{return}
The limsup of $|f_n|$ equals $\sup_{k\ge0}|a_k|$ in the extended reals.
It is at least one. If it is finite, all roots of $P$ are simple and have
modulus one.
Thus $C$ is sharp exactly when $|M_C(X)|\le q^{X/2}$ for every integer
$X\ge1$.
\end{theorem}
\begin{proof}
If $a$ is unbounded, both sides are infinite. Suppose now that $a$ is bounded.
For any other solution $x$ of \eqref{rec}, set
\[
 B_{m,n}(x,a)=\sum_{k=1}^d p_k \sum_{j=0}^{k-1}
       x_{m+1+j}a_{n+d-k+j}.
\]
Sliding the inner sums gives
\[
 B_{m+1,n+1}-B_{m,n}
 =a_{n+d}\sum_{k=0}^dp_kx_{m+1+k}
  -x_{m+1}\sum_{k=0}^dp_k a_{n+d-k}=0
\]
by reciprocity. Inserting the initial entries at $n=0$ now yields
\[
 B_{m+n,n}(x,a)=B_{m,0}(x,a)=x_{m+1}-t x_m .
\]
For a root $z$, take $x_j=z^j$. If $|z|<1$, the left side tends to
zero as $n\to\infty$, forcing $z=t$. Noncancellation and reciprocity
therefore put all roots on the unit circle. A multiple root would also
give the solution $x_j=jz^j$. Substituting this solution and expanding $n+1+j$ gives
$B_{n,n}(x,a)=n z^n B_{0,n}((z^j)_j,a)+O(1)=n(z-t)+O(1)$
by boundedness of $a$, which is impossible.

Choose increasing $u_i$ for which the translates $(a_{u_i+j})_{j\ge0}$
converge coordinatewise. Put $r_i=u_{2i}-u_i\ge i$. After passing to
a subsequence, let $b_j=\lim_i a_{r_i+j}$. Comparing
$B_{m+u_{2i},u_i}(a,a)$ with $B_{m+u_i,u_i}(a,a)$ gives
$b_{m+1}-tb_m=a_{m+1}-ta_m$. Both $b$ and $a$ satisfy \eqref{rec},
so $(b_0-a_0)P(t)=0$. Thus $b=a$. Every entry is a subsequential limit,
which proves the assertions.
\end{proof}

For distinct unit roots, partial fractions and the reversible recurrence
\eqref{rec} give, also for negative indices by continuation,
\begin{equation}\label{weights}
 a_k=\sum_i h_i\beta_i^k,\qquad
 h_i=\frac{t-\beta_i^{-1}}{P'(\beta_i)}
     =q^{g-1}\frac{1-q/\alpha_i}{F'(\alpha_i)},\qquad \sum_i h_i=1 .
\end{equation}
Here the second formula for $h_i$ uses curve data. Indeed, the coefficient
of $(1-\beta_i z)^{-1}$ for $f$ is
$(t-\beta_i^{-1})/\prod_{j\ne i}(1-\beta_j/\beta_i)$, and the shift
divides it by $\beta_i^{d-1}$. We will also use a simultaneous return of the phases. From a convergent
subsequence of powers in the compact torus, take quotients of terms far
apart to obtain $n_\nu\to\infty$ with $\beta_i^{n_\nu}\to1$ for every $i$.

\subsection{Equality and stability}
Cha's formula under LI, as stated in \cite[Theorem~1.2]{humphries},
identifies the limsup with an absolute sum of weights.
Humphries \cite[Proposition~5.1]{humphries} determined the minimizers for
the unweighted inverse-derivative sum. The factor $t-z$ changes the
minimizer. The positivity of weights on the unit circle is also familiar
from positive trigonometric quadrature \cite{peherstorfer}. We give a
direct recurrence proof, including a quantitative estimate.

\begin{theorem}\label{energy}
Let $d=2g\ge2$ and $0<t<1$. Then
\begin{equation}\label{Pstar}
 \Pt(z)=1+z^d-t(z+z^{d-1})
\end{equation}
has distinct nonreal unit roots and gives $\limsup|f_n|=1$ without LI.
More precisely, put $b_0=0$ and $b_{n+1}=tb_n+a_n$. Then
\begin{equation}\label{identity}
 \sum_{j=0}^{L-1} a_{n+j}^2+(1-t^2)b_n^2=1\quad(n\ge0).
\end{equation}
\end{theorem}
\begin{proof}
At a root $z$, $z^L(z-t)=tz-1$. Since
$|z-t|^2-|tz-1|^2=(1-t^2)(|z|^2-1)$, either
$|z|<1$ or $|z|>1$ gives a contradiction. Direct substitution excludes $\pm1$.
The recurrence reads $a_{n+L+1}=ta_{n+L}+ta_{n+1}-a_n$.
Induction from $a_L=t$ gives $a_{n+L}=ta_n-(1-t^2)b_n$, whence
\[
 a_{n+L}^2+(1-t^2)b_{n+1}^2=a_n^2+(1-t^2)b_n^2.
\]
This proves \eqref{identity} by sliding the window from $n=0$.
Consequently $|a_n|\le1$. Theorem~\ref{return} gives equality of the
limsup and excludes any repeated root.
\end{proof}
For reference we give the approximation argument used below. It is a
form of Kronecker's theorem and is also the basis of the formal proof.
\begin{lemma}\label{torus}
Let $b,y\in(S^1)^r$. If $b^u=b^v$ implies $y^u=y^v$ for all
$u,v\in\mathbb N^r$ (multi-index notation), then $y$ belongs to the
closure of the powers of $b$.
\end{lemma}
\begin{proof}
For a linear form $L$ set $M=\sup_{n\ge0}|L(b^n)|$, where $b^n$
now denotes coordinatewise powering. In $L(b^n)^k$ collect terms
with the same frequency $\gamma^n$. Each resulting coefficient has
absolute value at most $M^k$, by averaging against $\bar\gamma^n$.
There are at most $(k+1)^r$ frequencies, since every exponent belongs
to $\{0,\ldots,k\}$. The assumption allows the identical grouping
at $y$, each group contributing the same coefficient times a unit phase.
Thus $|L(y)|^k\le(k+1)^r M^k$, so $|L(y)|\le M$.
Adjoining the constant coordinate $1$ preserves the hypothesis and
extends the result to affine forms. Apply it to
$L(z)=\sum_i(1+z_i/y_i)$. Its modulus is $2r$ at $y$, and is strictly
smaller at every other point of the torus. Compactness now forces $y$
to lie in the closure.
\end{proof}

\begin{theorem}[Stability and an arithmetic gap]\label{gapbound}
Assume LI and set $B=\mathcal M(C)$, $t=q^{-1/2}$ and $L=2g-1$.
Write $P(z)=\sum_{k=0}^{L+1}p_kz^k$ and let $p_k^*$ denote the corresponding
coefficients of the extremal polynomial. Then for $1\le j\le L$,
\[
 |p_j-p_j^*|\le 2\sqrt{B^2-1}\sum_{0\le k<j}|p_k|.
\]
In particular, if $P$ differs from the extremal polynomial, then
\[
 B\ge\sqrt{1+\frac{1}{4(1+q^{-1/2})^2q^g}}.
\]
\end{theorem}

\begin{proof}
Select one $\beta_i$ from each conjugate pair. Write the shifted expansion
as $a_n=\sum_{i=1}^g\Re(w_i\beta_i^n)$, so that $w_i$ is twice the
shifted weight of $\beta_i$, $a_0=1$, $a_1=\cdots=a_{L-1}=0$, $a_L=t$,
and $B=\sum_i|w_i|$. Indeed LI makes distinct monomials in the selected
phases distinct, so Lemma~\ref{torus} gives density. Every tail is dense
by simultaneous return. Choose each phase to align its weight with the
positive real axis. The triangle inequality applied to
$\Re w_i+\mathrm i|\Im w_i|$ gives
\[
  1+\left(\sum_i|\Im w_i|\right)^2\le B^2.
\]
Multiply $P(\beta_i)=0$ by $w_i\beta_i^{-j}$ and sum real parts.
For $k\ge j$ the contribution multiplying $p_k$ is $a_{k-j}$.
For $k<j$, replacing $\beta_i^{k-j}$ by its conjugate changes the
real part by $-2\Im(w_i)\Im(\beta_i^{j-k})$. Hence
\[
 p_j-p_j^*=\sum_{k=0}^{L+1}p_k a_{|k-j|}
 =-2\sum_{k<j} p_k\sum_i\Im(w_i)\Im(\beta_i^{j-k}).
\]
The first equality uses the initial values, with both endpoints
contributing when $L=j=1$. This proves the coefficient estimate.

By reciprocity the first index $j$ for which $p_j\ne p_j^*$ is at most
$g$. Thus $\sum_{k<j}|p_k|\le1+t$. Since $q^{j/2}(p_j-p_j^*)$ is a
nonzero integer, $|p_j-p_j^*|\ge q^{-j/2}\ge q^{-g/2}$.
The displayed gap follows.
\end{proof}

\begin{corollary}\label{weighted}
Under LI sharpness is equivalent to $P=\Pt$. For $g\ge2$ this means
$F=\ext$. For $g=1$ the two terms in \eqref{Pstar} coincide, giving
$F=X^2-2X+q$. In both cases sufficiency is unconditional.
\end{corollary}
\begin{proof}
Kronecker's theorem gives density in the product of the $g$ circles,
so the maximum is attained in the closure by aligning each conjugate
pair. The coefficient estimate at $B=1$ forces all interior coefficients.
For the converse apply Theorem~\ref{energy}.
\end{proof}

We record two facts used below. For a simple root $\beta$ of any such $P$,
reciprocity gives $P'(\beta^{-1})=-\beta^{2-d}P'(\beta)$. Thus
\begin{equation}\label{real}
 h_\beta=\overline{h_\beta}
 \quad\Longleftrightarrow\quad
 t-\beta^{-1}=\beta^{d-2}(\beta-t)
 \quad\Longleftrightarrow\quad \Pt(\beta)=0 .
\end{equation}
Moreover all shifted weights for $\Pt$ are strictly positive. To see this,
write $\Pt=(1-tz)(1+B_0(z))$ with $B_0(z)=z^L(z-t)/(1-tz)$.
At a root, $B_0(\beta)=-1$, so logarithmic differentiation gives
\begin{equation}\label{positive}
 h_\beta^*=\left(L+\frac{1-t^2}{|\beta-t|^2}\right)^{-1}.
\end{equation}

\begin{remark}
For the extension arguments one can also dispense with the Weil root
bound over the base field. Assume only the divisor formula above,
reciprocity and the usual rule for splitting closed points. A point of
degree $h$ yields $\gcd(h,m)$ points of degree $h/\gcd(h,m)$ over the
degree-$m$ extension. The logarithmic derivative of the Euler product gives
$\#C(\F_{q^n})=q^n+1-\sum_i\alpha_i^n$. Substitution of $mn$ for $n$
therefore gives the powered spectrum with multiplicities by Newton's identities.

Suppose one extension has finite limsup. A root $\beta_i$ with
$|\beta_i|>1$ would place a pole of its series \eqref{series} inside
the unit disk unless $\beta_i^m=s^m$. In that case its reciprocal
partner and it contribute exactly $1+q^n$ to the power sum at every
multiple $n$ of $m$. Choose $n$ also divisible by the degree of one
closed point and with every $\alpha_j^n$ of positive real part, using
simultaneous return of the arguments along these multiples. The point
count would be nonpositive, although that closed point contributes.
Reciprocity now gives $|\beta_i|=1$ for all $i$.
\end{remark}

\section{Arithmetic of the extremal polynomial}\label{arithmetic}
In this section $g\ge2$. An integral Weil polynomial need not be the
characteristic polynomial of an abelian variety. We give the exact test here.

\begin{theorem}\label{honda}
The polynomial $\ext$ occurs on an abelian variety over $\F_q$ if and only if
\[
 a\ \text{is odd},\qquad\text{or}\qquad p=2,\qquad\text{or}\qquad
 p\not\equiv1\pmod{2^{v_2(g-1)+2}} .
\]
Its slopes are $0,1$ once each and $1/2$ with multiplicity $2g-2$.
\end{theorem}
\begin{proof}
Theorem~\ref{energy} gives the Weil property and simplicity of the roots.
The lower Newton polygon has vertices $(0,ga),(1,(g-1)a),(2g-1,0),(2g,0)$.
By Honda--Tate \cite[Theorems 7.1.7 and 7.1.8]{kedlaya}, a squarefree Weil polynomial without
real roots is realized exactly when every local degree over $p$ times the
corresponding slope is integral. Indeed the division algebra index is the
common denominator of its local invariants, and all other invariants vanish.
Only an odd degree at slope $1/2$ could obstruct realization. When $a$ is
odd, integrality of the valuation of a local factor's constant term forces
its degree to be even.

Suppose $s=p^f$. After $X=sZ$ the equation becomes
\begin{equation}\label{middle}
 s(Z^{2g}+1)=Z(Z^{2g-2}+1).
\end{equation}
The middle roots are the units. Put $c=g-1$. Their monic factor reduces to
$Z^{2c}+1$. Indeed there is one nonintegral root $r_-$ and one positive-valuation
root, both rational over $\Q_p$ by uniqueness. Remove $s(Z-r_-)$, which
reduces to a nonzero constant, and then the monic factor of the small root,
which reduces to $Z$. The remaining polynomial is monic with integral roots.

For odd $p$, write $c=p^bc_0$ with $p\nmid c_0$. The reduction is
$(Z^{2c_0}+1)^{p^b}$. Hensel factorization gives a block of degree
$ep^b$ for each residual orbit of degree $e$. Every local degree in this
block is divisible by $e$, and an odd $e$ forces an odd local degree.
All residual root orders have 2-part $D=2^{v_2(c)+2}$, and order $D$
itself occurs. If $p\not\equiv1\bmod D$, its order modulo $D$ is even
since the unit group is a 2-group. All orbit lengths are then even.
Otherwise a linear residual factor occurs.

For $p=2$, suppose a middle root $z$ generated an odd-degree extension.
Both residue degree and ramification index would be odd. Set $w=z^c=1+u$
with $v_2(u)>0$ by reduction. As $v_2(u)\ne1/2$,
\[
 v_2(w^2+1)=v_2(2+2u+u^2)=\min\{1,2v_2(u)\}\le1
\]
with the same conclusion for $u=0$. Equation~\eqref{middle} forces
$f=1$ and $v_2(u)>1/2$. Dividing $w^2+1=s(z^{2g}+1)/z$ by two and
reducing gives $1=\bar z+\bar z^{-1}$. A primitive cube root in the
residue field would force even residue degree, a contradiction.
\end{proof}

\begin{theorem}\label{factor}
For $g\ge2$ the polynomial $\ext$ is irreducible over $\Q$ except in
the following rows. In each row the displayed supersingular factor and
its complement are irreducible.
\begin{center}\smalltable
\begin{tabular}{ccl}
\toprule
$q$&Condition on $g$&Supersingular factor\\
\midrule
2&$1\bmod 4$&$X^2-2X+2$\\
2&$4\bmod 12$&$X^4-2X^3+2X^2-4X+4$\\
3&$2\bmod 6$&$X^2-3X+3$\\
4&$1\bmod 3$&$X^2-2X+4$\\
\bottomrule
\end{tabular}
\end{center}
When $\ext$ is irreducible, any abelian variety realizing it is absolutely
simple and satisfies LI.
\end{theorem}
\begin{proof}
Let $x$ be any root of $\ext$ and put $Y=x^2/q$, $U=Y^g$, $V=Y^{g-1}$.
The defining equation gives
\[
 x(V+1)=q(U+1),\qquad
 q(U+U^{-1}+2)=V+V^{-1}+2 .
\]
Indeed the second identity follows by squaring the first and using
$x^2=qY$. Neither $V+1$ nor $U+1$ can vanish, since simultaneous
vanishing would imply $Y=1$. In particular $Y$ determines $x$ rationally.
Multiplication of the second identity by $U$ gives
\[
 qY^{2g}-Y^{2g-1}+(2q-2)Y^g-Y+q=0.
\]
All nonintegral $Y$ in this equation belong to a single Galois orbit.
In fact the polynomial is primitive. If two integral irreducible factors
had nonunit leading coefficients, both coefficients would be divisible
by $p$ since $q$ is a prime power. The coefficient of $Y^{2g-1}$ would
then be divisible by $p$, which is impossible. Thus all $x$ for which
$Y$ is nonintegral are conjugate.

Now let $Y$ be an algebraic integer. All its conjugates have modulus one,
so $U^{-1}$ is integral by complex conjugation. Every conjugate of
$U+U^{-1}+1$ is real and belongs to $[-1,1]$ by the second identity.
The norm forces this integer to be $-1,0$ or $1$. The first value is
excluded by $U\ne-1$. At zero, $U$ has order three and
$V+V^{-1}=q-2$. Thus $q=2,3,4$ and $V$ has order $4,6,1$, respectively.
Since $Y=U/V$ and both $U,V$ are powers of $Y$, its order is $12,6,3$,
respectively. At one we have $q=2$, $V=1$ and $Y$ has order four.

Consequently $\zeta=x/s$ has order $8$ or $24$ for $q=2$, order $12$
for $q=3$, and order $3$ or $6$ for $q=4$. In the last case $V=1$ gives
$x=2(U+1)$ so the order is six. The remaining equation is
\begin{equation}\label{cyceq}
 s(\zeta^g+\zeta^{-g})=\zeta^{g-1}+\zeta^{1-g}.
\end{equation}
For clarity, for $(q,n)=(2,8),(2,24),(3,12),(4,6)$ the primitive exponents
$j$ in $\zeta=\exp(2\pi i j/n)$ that solve \eqref{cyceq} for some $g$ are,
respectively,
\[
 \{1,7\},\quad \{1,7,17,23\},\quad\{1,11\},\quad\{1,5\}.
\]
To verify, let $Z=\exp(2\pi i/n)$ and use
$s=Z+Z^{-1},Z^3+Z^{-3},Z+Z^{-1},2$, respectively. Reduce
\eqref{cyceq} modulo $\Phi_n(Z)$ for $0\le g<n$ and $(j,n)=1$.
This gives precisely the genus classes above. Multiplying the linear
factors for $sZ^j$ gives the table. The quadratics have negative
discriminant. The quartic cannot split into two integral Weil quadratics,
since their traces would have sum $2$ and product $-2$. The remaining
roots form the single nonintegral orbit found above, which contains
the slope-zero root. Simplicity excludes repeated factors. The calculation
is reproduced in \texttt{residues.py}.

For the factor containing the ordinary pair, select one normalized root per
conjugate pair. In a multiplicative relation modulo torsion, send any selected
root to the normalized slope-zero root up to sign by Galois conjugation.
The possible sign comes from the image of $s$ and has valuation zero.
Only the chosen exponent contributes to the valuation, which forces that exponent to vanish.
This is the full angle-rank argument of Dupuy, Kedlaya and Zureick-Brown
\cite[Proposition~3.1 and Corollary~3.9]{dkz} in the present setting.
In particular, if $\ext$ is irreducible, the powers $\alpha_i^m$ remain
distinct for every $m\ge1$. They form a single Galois orbit, proving simplicity
over every finite extension and hence absolute simplicity.
\end{proof}

\section{A Newton polygon obstruction}\label{newton}

We can assume $F$ squarefree by Theorem~\ref{return}. There are no real roots. Indeed, differentiating
$P(z)=z^{2g}P(1/z)$ at $z=\pm1$ shows that any root there is multiple. For each slope write
$H_\lambda=\sum_{\lambda_i=\lambda}h_i$. Formula~\eqref{weights}
and local Galois invariance give $H_\lambda\in\Q_p$.

\begin{lemma}[Stationarity]\label{stationary}
If $C$ is sharp then for every choice of the valuation above $p$,
\begin{equation}\label{tangent}
 \sum_i(2\lambda_i-1)h_i=\sum_\lambda(2\lambda-1)H_\lambda=0 .
\end{equation}
\end{lemma}
\begin{proof}
Let $T$ be the closure of the powers of $(\beta_i)_i$ in $(S^1)^d$.
The simultaneous return after \eqref{weights} shows that every tail is
dense in $T$. The real-valued function $\sum_i h_i z_i$ on $T$ is
bounded in modulus by one and equals one at the identity.
The characters trivial on $T$ are the vectors $b\in\Z^d$ with
$\prod_i\beta_i^{b_i}=1$. Taking valuations gives
$\sum_i b_i(2\lambda_i-1)=0$. By Lemma~\ref{torus}, applied to each
pair of nonnegative multi-indices with difference $b$, the path $(e^{ix(2\lambda_i-1)})_i$ lies in $T$.
This use of valuations is related to the angle-rank criterion in
\cite{dkz}. Differentiation at the maximum $x=0$ gives \eqref{tangent}.
All terms are algebraic, so we may now read the identity $p$-adically.
\end{proof}

For a monic separable polynomial $U$ of degree $m$, interpolation gives
\begin{equation}\label{inter}
 \sum_{U(u)=0}\frac{R(u)}{U'(u)}=[X^{m-1}](R\bmod U).
\end{equation}
Here the denominator of the rational function $R$ must be invertible
modulo $U$. Indeed the coefficient of $X^{m-1}$ in the Lagrange basis
element for $u$ is $1/U'(u)$. Working with an integral representative
controls the sum even if the individual derivatives are very small.

\begin{theorem}\label{obstruction}
Let $g\ge2$ and $r\ge2$. Then $C$ fails the sharp bound if
\[
 v_p(2\lambda-1)>-a(r-1)\min(\lambda,1-\lambda)
 \qquad(0<\lambda<1,\ \lambda\ne\tfrac12)
\]
for every indicated slope. It suffices that all their denominators be
prime to $p$. More generally, a sufficient condition is
\[
 a(r-1)>\max_{1\le e\le g-r} e\max\{0,v_p(e)-v_p(2)\},
\]
with empty maximum zero. This includes ordinary curves and holds if
$p>g-r$ or $a>g\log_p g$. It always holds for $g-r\le2$, and for
$g-r\le3$ in characteristic two.
\end{theorem}
\begin{proof}
Write $F=UV$ over $\Z_p$, where $U$ is the monic degree-$r$ unit-root
factor. Modulo $p$, $V=X^{2g-r}$. Thus $X$ and $V$ are units in
$\Z_p[X]/U$, since they are invertible after reduction. Apply
\eqref{inter} to $(1-q/X)/V$ and use \eqref{weights} to obtain
$H_0\in q^{g-1}\Z_p$. The reciprocal identity for $F$ gives
\begin{equation}\label{dual}
 F'(q/\alpha)=-q^{g-1}\alpha^{2-2g}F'(\alpha),\qquad
 h_{q/\alpha}=\frac{\alpha^{2g-2}(\alpha-1)}{F'(\alpha)} .
\end{equation}
For $H_1$ the representative of $X^{2g-2}(X-1)/V$ modulo $U$
reduces to $X^{r-2}(X-1)$, monic of degree $r-1$. Thus
\begin{equation}\label{congruence}
 H_0\equiv0,\qquad H_1\equiv1\pmod{p\Z_p}.
\end{equation}

For any interior slope $\lambda$ take a root $y$ of that slope and set
$d_i=\alpha_i$ if $\lambda_i<\lambda$, $d_i=y$ otherwise. Then
\[
 F(yZ)=D\,U_\lambda(Z)W(Z),\qquad
 D=\prod_i d_i,\quad U_\lambda(Z)=\prod_{\lambda_i=\lambda}(Z-\alpha_i/y).
\]
Each remaining factor of $W$ is $(yZ-\alpha_i)/d_i$. Modulo the maximal
ideal of the splitting field it becomes either $-1$ or $Z$. Thus $ZW$ is
invertible in the integral quotient by $U_\lambda$, whose roots are units.
The identity $yF'(yZ)=D U_\lambda'(Z)W(Z)$ at these roots and the
integrality of $q/y$ allow us to apply \eqref{inter} to
$(Z-q/y)/(ZW)$. We obtain
\[
 a^{-1}v_p(H_\lambda)\ge
 g-1+\lambda-\sum_i\min(\lambda,\lambda_i)
 \ \ge\ (r-1)(1-\lambda).
\]
Indeed the $r$ slopes equal to one imply
$\sum_i\min(\lambda,\lambda_i)\le g-r(1-\lambda)$.
Hence every weighted interior sum in \eqref{tangent} reduces to zero under
the stated hypothesis. This contradicts \eqref{congruence}.

Write $\lambda=b/e$ in lowest terms. Since $(b,e)=1$, the denominator
of $2\lambda-1$ is $e/\gcd(2,e)$. Thus the negative part of its valuation
is exactly $\max\{0,v_p(e)-v_p(2)\}$. By the local invariants in
Honda--Tate, both this slope and its dual have multiplicities divisible
by $e$. Hence $e\le g-r$. Now use $\min(\lambda,1-\lambda)\ge1/e$
and $v_p(e)\le\log_p g$. For the small values of $g-r$ in the statement
the maximum vanishes.
\end{proof}

\begin{theorem}\label{two}
Let $g\ge2$. If the Newton polygon has exactly two slopes, then $\M(C)>1$.
\end{theorem}
\begin{proof}
The ordinary case follows from Theorem~\ref{obstruction}. Otherwise the
slopes are $\lambda,1-\lambda$ with $0<\lambda<1/2$, both of multiplicity
$g$. Sharpness would give $H_\lambda=H_{1-\lambda}=1/2$ by
\eqref{tangent} and \eqref{weights}. The interpolation estimate
above, before using $r\ge2$, yields
\[
 v_p(H_\lambda)\ge a\big(g-1-(2g-1)\lambda\big)
                  \ge a(g-1)/(2g)>0.
\]
Indeed $g\lambda$ is integral and less than $g/2$, so
$\lambda\le(g-1)/(2g)$. This contradicts $v_p(1/2)\le0$.
\end{proof}

\begin{remark}
The genus restriction matters. Over $\F_3$ the elliptic curve
$y^2=x^3+2x^2+2$ has two rational points and ordinary trace two.
It is sharp by Corollary~\ref{weighted}.
\end{remark}

\section{The mixed case and constant extensions}\label{mixed}

\begin{theorem}\label{half}
Suppose $g\ge2$ and all slopes belong to $\{0,\frac12,1\}$, with at least
one nonhalf slope. Then $C$ is sharp if and only if $F=\ext$.
\end{theorem}
\begin{proof}
Sufficiency follows from Theorem~\ref{energy}. For necessity,
Theorem~\ref{obstruction} leaves $r=1$. By \eqref{tangent} the two
outer weights coincide and hence are real. Their roots lie in one rational
irreducible factor $F_M$. Since the last expression in \eqref{weights}
is rational in $\alpha_i$ over $\Q$, Galois conjugation gives equality of
each pair of weights in this factor. By \eqref{real}, $F_M$ divides $\ext$.
All other rational factors are supersingular. This proves necessity when
$\ext$ is irreducible.

\smallskip\noindent\emph{Positivity on the mixed factor.}
In the exceptional rows of Theorem~\ref{factor} write $P=P_M S$,
$\Pt=P_M S_*$ for the normalized factors and let $H_M$ be the sum of the
mixed weights. Restrict $k$ in \eqref{weights} to multiples of the common
order of the roots of $S$. The mixed angles remain independent on this
subsequence by the valuation argument in Theorem~\ref{factor}. Thus
\[
 |1-H_M|+\sum_{\beta\ \mathrm{mixed}}|h_\beta|\le1.
\]
Since the mixed weights are real and nonzero, equality in the triangle
inequality forces them all positive and $0<H_M\le1$.

\smallskip\noindent\emph{Listing the alternatives.}
Return to integral monic polynomials and write
$\ext=M_g E$, $F=M_g G$ with $M_g=F_M$.
Every root of $G$ has positive valuation. Its nonleading coefficients are
divisible by $p$, since they are rational integers of positive valuation
or zero. Thus for quadratic $G=X^2-bX+q$, one has $p\mid b$ and
$|b|<2\sqrt q$. Removing the target trace leaves the alternatives below.
For $q=2$ in degree four write $G=X^4+2AX^3+2BX^2+4AX+4$,
where $A,B\in\Z$.
The normalized quadratic in $u=z+z^{-1}$ is
$u^2+A\sqrt2 u+B-2$. Its two distinct roots lie in $(-2,2)$.
The vertex, discriminant and endpoint tests give
\[
 A^2<8,\qquad 2A^2>4(B-2),\qquad B+2>0,\qquad (B+2)^2>8A^2 .
\]
For $|A|\le2$ these inequalities give the target $(-1,1)$ and the six
pairs in the table.

\smallskip\noindent\emph{A periodic mass calculation.}
Suppose $G\ne E$. Since $E$ is irreducible of the same degree, $E$ and
$G$ are coprime. For each row with $g=g_0+ek$ the alternative $G$
divides $X^{2e}-q^e$ by direct polynomial division. For a root $x$ of
$G$ the four terms in \eqref{Fstar} therefore give
\[
 M_g(x)E(x)=q^{ek}M_{g_0}(x)E(x).
\]
We may cancel $E(x)$. As $G$ has simple roots disjoint from $M_g$, we
can compute the complementary mass in a quotient of degree at most four,
regardless of $g$. By \eqref{inter},
\[
 1-H_M=\sum_{G(x)=0}\frac{q^{g-1}(1-q/x)}{M_g(x)G'(x)}
 =q^{g_0-1}[X^{\deg G-1}]
 \left(\frac{X-q}{X M_{g_0}(X)}\bmod G(X)\right).
\]
In particular $H_M$ is constant along the whole progression. The entries
in the last column correspond in order to those in the preceding column.
\begin{center}\smalltable
\begin{tabular}{ccll}
\toprule
$q$&$g$ ($k\ge0$)&Alternative trace or $(A,B)$&$H_M$\\
\midrule
2&$5+4k$&$0,-2$&$0,0$\\
3&$2+6k$&$0,-3$&$3/2,-3$\\
4&$4+6k$&$0,-2$&$5/4,0$\\
4&$7+6k$&$0,-2$&$0,0$\\
2&$4+12k$&$(-1,2),(0,-1),(0,0)$&$5/4,5,3/2$\\
 &&$(0,1),(1,1),(1,2)$&$-1,-5,7/4$\\
\bottomrule
\end{tabular}
\end{center}
For example, when $q=3$, $g_0=2$ and $b=0$, we have
$M_2=X^2+2X+3$ and $XM_2\equiv-6\bmod X^2+3$. Hence
$1-H_M=3(-1/6)=-1/2$. The remaining entries use the same division,
recorded in \texttt{residues.py} and checked in Lean. None of the fourteen
values lies in $(0,1]$. This proves necessity.
\end{proof}

The next result allows the original curve to fail the bound. It compares
two arbitrary extensions, neither of which need contain the other.
\begin{theorem}[Uniqueness of a sharp extension]\label{unique}
Let $g\ge2$ and suppose the Newton slopes of $C/\mathbb F_q$ lie in
$\{0,\tfrac12,1\}$, with at least one slope different from $\tfrac12$.
There is at most one positive integer $k$ for which
$C/\mathbb F_{q^k}$ satisfies the sharp Mertens bound.
In particular, a sharp curve in this class loses sharpness over every
proper constant-field extension.
\end{theorem}

\begin{proof}
Write $q=p^a$ and $A=a(g-1)$. Suppose $1\le m<n$ are two such
degrees. Theorem~\ref{obstruction} applied over either extension forces
$p$-rank one. The unique unit root $u$ over the base lies in $\Q_p$,
since the local Galois group fixes it. At each sharp degree $k$, the
two outer weights agree by \eqref{tangent}. Substitution in \eqref{dual}
shows that $u^k$ is a root of $F_{g,q^k}$, independently of any
irreducibility assertion.
For $k=m,n$, the extremal equation gives
\[
 u^k=1+p^{kA}c_k,\qquad
 c_k=\frac{u^k-q^k}{u^{k(2g-1)}}\equiv1\pmod{p^{ak}}.
\]
Indeed the displayed fraction is a unit, so $u^k\equiv1\pmod{p^{kA}}$
and $kA\ge ak$.

Put $\epsilon=v_p(2)$ and assume first $mA>\epsilon$.
For $k=m,n$ and $r\ge1$, the binomial theorem gives
\[
 \frac{(u^k)^r-1}{r p^{kA}}\equiv c_k\pmod{p^{kA-\epsilon}}.
\]
The linear term is $c_k$. The term of index $j\ge2$ has valuation at least
$(j-1)kA-v_p(j)$, since $\binom rj/r=\binom{r-1}{j-1}/j$.
This is at least $kA-\epsilon$, using $v_p(j)\le j-2+\epsilon$
for $j\ge2$. The modulus has positive exponent and $c_k$ is a unit.
Comparing valuations and then unit parts of the two expansions of
$u^{mn}-1$, using $c_k\equiv1\pmod{p^{ak}}$, gives
\[
 mA+v_p(n)=nA+v_p(m),\qquad
 \frac{n}{p^{v_p(n)}}\equiv\frac{m}{p^{v_p(m)}}\pmod{p^{am-\epsilon}} .
\]
For $m=1$ the valuation equality implies
$n\ge p^{(n-1)A}>n$ unless $n=p=2$ and $A=1$, excluded here.
For $m\ge2$ the displayed congruence is impossible, since
\[
 0<\frac{n}{p^{v_p(n)}}<\frac{m}{p^{v_p(m)}}\le m\le 2^{m-1}\le p^{am-\epsilon}.
\]
Here $n=m+(n-m)<m2^{n-m}\le m p^{A(n-m)}$ gives the strict inequality.

The remaining case is $p=2$, $m=A=1$, so $q=g=2$.
Then $v_2(u-1)=1$ and $v_2(u+1)=3$, since the base polynomial takes value
$8$ at $-1$, and every other root has positive valuation.
For odd $n$, $v_2(u^n-1)=1$. For even $n$,
$v_2(u^n-1)=3+v_2(n)$ by successive squaring from $u^2$,
since $v_2(u^2-1)=4$.
Neither value equals $n$ for $n>1$, as follows by checking $2$ and $4$
directly and using $3+\log_2 n<n$ for $n\ge6$.
\end{proof}

\subsection{Finiteness for every nonsupersingular curve}

Even when the slopes are unrestricted, one can separate the two terms of the numerator in \eqref{series}
along an arithmetic progression of extension degrees.

\begin{theorem}\label{finite}
For a nonsupersingular curve $C$ of genus $g\ge1$ put
$D=2d\,2^{(d-1)^2}$, where $d=2g$. Then
\[
 \#\{m\ge1:\M(C_m)=1\}\le (D-1)3^{d+D+1}.
\]
This bounds the number of sharp degrees, with no estimate for the largest one.
\end{theorem}
\begin{proof}
Fix the valuation and put $v_i=2\lambda_i-1$. These numbers are unchanged
by extension when slopes are normalized with the new field size. By
symmetry $v_{\min}=\min_i v_i<0$. For distinct nonzero nodes $x_i$ put
\[
 D_i(x)=\prod_{j\ne i}(x_i-x_j),\qquad
 U(x)=\sum_i v_i\prod_{j\ne i}\frac{-x_j}{x_i-x_j},\qquad
 V(x)=\sum_i\frac{v_i}{D_i(x)}.
\]
For $x_i=\beta_i^m$ one has $\prod_i x_i=1$ and $d$ is even, so the
product in $U$ equals $-1/(x_i D_i(x))$. Sharpness forces distinct nodes
and, by Lemma~\ref{stationary},
\[
 U(\beta^m)+s^{-m}V(\beta^m)=0 .
\]
Put $\Delta(x)=\prod_i D_i(x)$, $A=\Delta U$, $B=\Delta V$. These are
polynomials. In $A$ and $B$ each summand is a monomial times
$\prod_{j\ne i}D_j(x)$, a product of $(d-1)^2$ binomials. Thus
\[
 W_m=A(\beta^m)+s^{-m}B(\beta^m)
\]
is a sum of at most $D$ exponentials in $m$, with bases that are monomials
in $\beta_1,\ldots,\beta_d,s^{-1}$. Every sharp degree is a zero of $W$.

We claim that no infinite arithmetic progression of zeros contains a sharp
degree. Otherwise, starting at that degree, we have zeros at $m=m_0+\ell n$
for all $n\ge0$ with $\ell>0$ and distinct nodes $c_i=\beta_i^{m_0}$. Expand $A=\sum_e A_e x^e$ using
multi-indices $e$. On this progression the bases of the exponentials
arising from $A$ have modulus one, and those from the second term have
modulus $s^{-\ell}<1$. Linear independence of distinct exponential
sequences by the Vandermonde determinant gives
\[
 \sum_{e:\,(\beta^e)^\ell=\xi} A_e c^e=0
 \quad\text{for each base }\xi .
\]
Within any such group $e\cdot v$ is constant, by taking the valuation
of $(\beta^e)^\ell$. Thus for every real $R>1$ we have
$A((c_i R^{v_i})_i)=0$. These nodes remain distinct, since unequal
slopes give unequal moduli and equal slopes preserve the ratios. Hence
$U((c_i R^{v_i})_i)=0$.

Let $R\to\infty$. In the product defining $U$, a node above the minimum
has a factor tending to zero from a minimum node, and all other factors
stay bounded. At a minimum node all factors from higher nodes tend to one.
The remaining products, summed over the minimum nodes, add to one by
Lagrange interpolation of the constant polynomial at zero on those nodes.
The limit is therefore $v_{\min}\ne0$, a contradiction.

For finiteness alone one could now use Skolem--Mahler--Lech \cite{lech}.
Quantitative bounds are also known for general recurrences \cite{ess}.
We give a direct count that exploits the common integral polynomial of
the Frobenius roots.

\smallskip\noindent\emph{A zero estimate.}
Let $\ell$ be prime. Suppose a subring $R\subset\C$ contains the inverses
of all integers prime to $\ell$ and does not contain $1/\ell$. We claim
that for $r\le D$, $a_i\in\C$ and $y_i\in R$, the sequence
\[
 w_n=\sum_{i=1}^r a_i(1+\ell^D y_i)^n\qquad(n\ge0)
\]
either vanishes identically or has at most $D-1$ distinct zeros.

Write $z_k=\sum_i a_i y_i^k$. The $R$-module $M$ generated by
$z_0,\ldots,z_{D-1}$ contains all $z_k$ by the monic recurrence with
polynomial $\prod_i(X-y_i)$. Suppose there are $D$ distinct zeros
$n_1,\ldots,n_D$. Take $H$ larger than all $n_i$ and $D$. The polynomial
\[
 \sum_{k=0}^{H-1}\frac{\ell^{Dk}z_k}{k!}\,
 X(X-1)\cdots(X-k+1)
\]
takes value $w_{n_i}=0$ at each $n_i$, using the empty product at $k=0$.
Its remainder modulo $\prod_i(X-n_i)$ is zero. The falling factorials have
integral remainders and those of degree below $D$ are unchanged. For $k\ge D$,
$v_\ell(k!)<k$, so the coefficients contributed by the tail belong to
$\ell^{D(D-1)+1}M$. Evaluating the low-degree part at $n=0,\ldots,D-1$ gives
\[
 \sum_{k=0}^n\binom nk\ell^{Dk}z_k\ \in\ \ell^{D(D-1)+1}M .
\]
Successively eliminating the preceding terms gives
$\ell^{Dn}z_n\in\ell^{D(D-1)+1}M$, so each generator belongs to $\ell M$.
For the column of generators $z$ write $z=\ell Cz$ with $C$ over $R$.
Then $\det(I-\ell C)$ annihilates $z$ and is nonzero since it reduces to
one modulo the proper ideal $\ell R$. Thus all moments vanish, proving
the claim by binomial expansion.

\smallskip\noindent\emph{Choosing the progressions.}
Take $\ell\in\{2,3\}$ prime to $q$. Let $R$ consist of algebraic integers
divided by integers prime to $\ell$. This ring satisfies the hypotheses
since rational algebraic integers are integers. The numbers $\alpha_i,s$
are units in $R$, by reciprocal pairing and $s^2=q$.
Reduce $1,X,\ldots,X^{\ell^{d+2}}$ modulo the monic polynomial
$F(X)(X^2-q)$ and then modulo $\ell$. There are at most $\ell^{d+2}$
coefficient vectors. A collision, evaluated at the roots, gives an integer
$1\le b\le\ell^{d+2}$ with $\alpha_i^b\equiv s^b\equiv1\bmod\ell R$ for
every $i$. Raising to the $\ell$th power increases the congruence exponent
by at least one. Thus with $L=b\ell^{D-1}$ every exponential base of
$W$ has $L$th power in $1+\ell^D R$.

On each residue class modulo $L$ the zero estimate applies. If $D$
sharp degrees occurred there, the progression would vanish identically,
contradicting the first part of the proof. This gives at most
$(D-1)L\le(D-1)3^{d+D+1}$ sharp degrees.
\end{proof}

\begin{remark}
The count also implies the bound $\exp((6J)^{3J})$ with $J=2d!$
obtained by applying \cite[Theorem~1.2]{ess} after clearing a single
Vandermonde. Indeed $2d\le D\le2^{d^2}$ and $d^2+3\le6d!$, so
$\log((D-1)3^{d+D+1})\le8D\le 2^{3J}\le(6J)^{3J}$.
\end{remark}

\section{Supersingular curves}\label{supersingular}

Suppose all slopes equal $1/2$. Here is a direct proof of the common
order property. For every $n\ge1$ the power sum
\[
 \sum_i\beta_i^{2n}=q^{-n}\bigl(q^{2n}+1-\#C(\F_{q^{2n}})\bigr)
\]
is integral at $p$ by the slopes, and has no other possible denominators.
It is therefore an integer. Along a simultaneous return of the squares
of the phases it approaches $2g$. It must equal $2g$ at some positive
index, where equality of real parts forces every $\beta_i^{2n}=1$.
Repetition implies infinite limsup.
Otherwise choose any even common multiple $N$ of their orders. Set
\begin{equation}\label{block}
 Q(z)=\frac{1-z^N}{P(z)}=\sum_{j=0}^{N-1}c_jz^j,\qquad c_{j+N}=c_j .
\end{equation}
Padding gives $c_{N-1}=0$ because $d\ge2$. The series for $1/P$ has
this periodic block, so \eqref{series} gives
\begin{equation}\label{maximum}
 \M(C)=\max_{0\le i<N}|c_i/s-c_{i-1}|.
\end{equation}
Call a block \emph{flat} if all entries belong to $\{-1,0,1\}$.

\begin{theorem}\label{blocks}
A supersingular curve is sharp exactly when $P$ is squarefree and the
applicable test below holds, with cyclic indices.
\begin{enumerate}
\item If $q$ is square, the block is flat and $c_ic_{i-1}\ge0$ for every $i$.
\item If $q$ is nonsquare and $q>2$, then $P$ is even and the block is flat.
\item If $q=2$, write $c_{2j}=A_j$, $c_{2j+1}=\sqrt2 B_j$. Then
$A_j,B_j\in\Z$ and
\[
 |A_{j+1}-2B_j|\le1,\qquad |B_j-A_j|\le1.
\]
These imply $|A_j|\le2$ and $|B_j|\le1$.
\end{enumerate}
\end{theorem}
\begin{proof}
The $p_i$ are algebraic integers since the $\beta_i$ are roots of unity.
Also $s^i p_i\in\Z$. When $s$ is integral, $P$ and the inverse series
therefore have integer coefficients. If $c_i\ge2$, then
$c_{i+1}\ge s(c_i-1)\ge2$ by \eqref{maximum}, contradicting eventual
return to $c_0=1$. The negative case is identical after changing sign.
For a flat block, exactly the opposite adjacent signs violate the bound.

For nonsquare $q=ph^2$ the even coefficients of $P$ are integers, and
the odd ones lie in $\sqrt p\,\Z$. Indeed a rational multiple $u\sqrt p$
that is integral has integral norm $-pu^2$, forcing $u\in\Z$.
The same parity statement follows recursively for $1/P$. With
$c_{2j}=A_j,c_{2j+1}=\sqrt p B_j$ the inequalities become
\[
 (A_{j+1}-ph B_j)^2\le ph^2,\qquad |B_j-hA_j|\le h .
\]
Unless $(p,h)=(2,1)$ we have $(ph-1)^2-ph^2=ph((p-1)h-2)+1>0$.
Thus $B_j\ge1$ forces $A_{j+1}\ge2$ and then $B_{j+1}\ge1$, impossible
by periodicity. Similarly $B_j\le-1$ is impossible. Hence the odd
coefficients vanish, the even ones are flat, and inversion makes $P$
even. The converse follows directly from \eqref{maximum}.

At $q=2$ integrality gives the stated inequalities. If $B_j\ge2$ then
$A_{j+1}\ge3$ and $B_{j+1}\ge2$, again impossible. Negating gives the
opposite bound and the second inequality gives $|A_j|\le2$.
\end{proof}

\begin{corollary}\label{density}
For a supersingular curve fix an even common order $N$. Except possibly
at $q=2,m=1$, sharpness over $\F_{q^m}$ depends only on $\gcd(m,N)$.
If $q=2$ and some $m>1$ prime to $N$ is sharp, the base is sharp as well.
Let $\mathcal D$ be the successful divisors of $N$, testing the class of
1 at $N+1$ if $q=2$. The natural density of sharp degrees is
\[
 \frac1N\sum_{e\in\mathcal D}\varphi(N/e).
\]
For every curve the set of sharp degrees is either finite or has positive
rational density. The latter case requires supersingularity.
\end{corollary}
\begin{proof}
The normalized multiset over the extension is $(\beta_i^m)_i$.
Equal gcds imply $m'\equiv um\bmod N$ for a unit $u\bmod N$, as seen
prime power by prime power. The automorphism $\zeta_N\mapsto\zeta_N^u$
extends to the compositum with $\Q(s)$. It sends the original normalized
multiset to itself or its negative, according to the sign of the image of
$s$. Even powers kill the sign, and a square ground field always gives
positive sign. At odd powers over nonsquare fields of size greater than
two the test requires evenness, which is invariant under sign and makes
the two polynomials identical when it holds. Repetition is invariant as
well. In the exceptional class above, $m$ is odd, so the even polynomial
and its flat block descend unchanged. With odd entries zero this block
passes the binary test. Count residue classes and apply Theorem~\ref{finite}.
\end{proof}

\subsection{Enumerating all blocks in a fixed genus}\label{enum}
The test gives a finite search without a list of cyclotomic orders. Enumerate
the permitted words $c_0=1,c_1,\ldots,c_g$ by the bounds and adjacent
tests of Theorem~\ref{blocks}. In the nonsquare case $q>2$ set all odd
coefficients to zero. For $q=2$ store the integer multiplier of $\sqrt2$
at odd indices, contributing a factor two in each odd--odd product.
For each word recover $P$ by
\[
 p_0=1,\qquad p_i=-\sum_{j=0}^{i-1}p_j c_{i-j}\ (1\le i\le g),\qquad
 p_{2g-i}=p_i\ (0\le i<g).
\]
Generate the full reciprocal sequence from $c_0=1$ and zero values at
negative indices by $c_i=-\sum_{j=1}^{2g}p_jc_{i-j}$ for $i>0$.
Keep the parity and last $2g$ entries. Stop at the first violation or
the first return to the initial state.

This is exhaustive because the last coefficient of $P$ is one, so the
state update is reversible and any trajectory remaining in the finite
alphabet returns to the initial state. A return after $N$ steps yields
$P\sum_{i<N}c_i z^i=1-z^N$, certifying squarefreeness and the root-of-unity
condition. The last zero entries ensure that the cyclic junction passes.
The table records the number of allowed prefixes, the number accepted,
the last index of first failure, and the largest first return among
accepted words. A dash means no failure.
\begin{center}\smalltable
\begin{tabular}{clrrrr}
\toprule
$g$&Field size&Prefixes&Accepted&Last failure&Max.\ return\\
\midrule
2&square&5&4&3&12\\
 &nonsquare $>2$&3&3&--&12\\
 &$2$&5&4&3&24\\
\addlinespace
3&square&12&6&5&18\\
 &nonsquare $>2$&3&2&4&12\\
 &$2$&10&2&5&12\\
\addlinespace
4&square&29&8&15&30\\
 &nonsquare $>2$&9&5&6&24\\
 &$2$&24&6&8&24\\
\bottomrule
\end{tabular}
\end{center}
The file \texttt{FiniteBlocks.lean} verifies the integer recurrences and
the completeness of these lists. The program
\texttt{spectra.py} verifies the polynomial products for the accepted
blocks. Geometric realization can remove entries.

\section{Spectra in small genus}\label{small}
Write $\Phi_n$ for the $n$th cyclotomic polynomial in $z$.
Recall that $F(X)=X^{2g}P(s/X)$. For square $q$ and a squarefree product
of $\Phi_n$ with $n>2$, the Honda--Tate test requires even local degree
at $p$ for every factor. For $n=p^v n'$ with $p\nmid n'$ the degree is
$\varphi(p^v)\ord_{n'}(p)$, with order one modulo one.
For nonsquare $q$, half-integral valuations automatically force even local
degrees for every squarefree supersingular candidate with integral $F$.

\begin{theorem}[Genus two]\label{surface}
The following list gives exactly the sharp genus-two spectra. Each row is
realized by a Jacobian over every field satisfying its restrictions. The
first row gives $F$, and the remaining rows give $P$.
\begin{center}\smalltable
\begin{tabular}{lll}
\toprule
Case&Polynomial&Condition\\
\midrule
$p$-rank one&$X^4-X^3-qX+q^2$&$a$ odd, $p=2$, or $p\equiv3\bmod4$\\
\addlinespace
$q$ square&$\Phi_8$&$p\not\equiv1\bmod8$\\
&$\Phi_{10}$&$p\not\equiv1\bmod5$\\
&$\Phi_{12}$&$p=2$ or $p\equiv5\bmod12$\\
&$\Phi_3\Phi_6$&$p\equiv2\bmod3$\\
\addlinespace
$q$ nonsquare&$\Phi_{12}$&$p\ge5$ and $p\equiv2\bmod3$\\
&$\Phi_8$ or $\Phi_3\Phi_6$&all $p$\\
$q=2$&$1-\sqrt2 z+z^2-\sqrt2 z^3+z^4$&always\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
Slope multiplicities force all slopes into $\{0,1/2,1\}$, so the first
row follows spectrally from Theorem~\ref{half}. Its abelian realization
is Theorem~\ref{honda}. Apply Howe--Nart--Ritzenthaler
\cite[Theorem~1.2, Tables~1.1 and 1.2]{hnr}, abbreviated HNR.
The simple cases with quartic coefficients $(a_1,a_2)=(-1,0)$ are
permitted, as is the split case at $q=3$ with elliptic traces $3,-2$.

Section~\ref{enum} gives the supersingular candidates before imposing
the field restrictions. For squares the three single cyclotomic factors
$\Phi_8,\Phi_{10},\Phi_{12}$ require $p\not\equiv1$ modulo $8,5,12$,
respectively, by the degree test. For $\Phi_{12}$ one must also apply
the first row of HNR's simple table. In fact
\[
 F=X^4-qX^2+q^2,\qquad a_1=0,\qquad a_2=-q.
\]
Thus $a_1^2-a_2=q$ and $a_2<0$. When $p\equiv1\bmod3$ every prime
divisor of $a_2$ is $1\bmod3$, so there is no principal polarization
\cite{hmnr}. This eliminates $p\equiv7\bmod12$ even though the abelian
surface exists. HNR also excludes $p=3$ and $p\equiv11\bmod12$ for square
$q$. The product $\Phi_3\Phi_6$ has traces $\pm s$, which occur for
$p\not\equiv1\bmod3$ by Waterhouse \cite{waterhouse}. HNR excludes
the split case at $p=3$.

For nonsquares the three even candidates have $F=X^4+BqX^2+q^2$,
$B=-1,0,1$. A rational splitting requires opposite integral traces
$\pm u$ with $u^2=(2-B)q$. The only possibilities are $B=-1,p=3$
and $B=0,p=2$. The former is excluded and the latter allowed by the
split table. For $B=-1$ the simple cases lose $p=2$ by HNR and all
$p\equiv1\bmod3$ by the same polarization test. No other simple even
case is excluded. The extra polynomial at $q=2$ gives the irreducible
quartic of Theorem~\ref{factor}, which HNR permits.
\end{proof}

\begin{theorem}[Genus three]\label{three}
A genus-three curve is sharp precisely when
$F=X^6-X^5-q^2X+q^3$ or when its normalized polynomial is in the
following list. The last column gives the abelian realization condition.
\begin{center}\smalltable
\begin{tabular}{lll}
\toprule
Field size&Supersingular $P$&Abelian realization\\
\midrule
square&$\Phi_4\Phi_8,\ \Phi_4\Phi_{12}$&$p\not\equiv1\bmod4$\\
&$\Phi_6\Phi_{12},\ \Phi_9,\ \Phi_{18}$&$p\not\equiv1\bmod3$\\
&$\Phi_{14}$&$p=7$ or $p\bmod7\in\{3,5,6\}$\\
nonsquare&$1+z^6,\ 1+z^2+z^4+z^6$&all $p$\\
\bottomrule
\end{tabular}
\end{center}
In characteristic two over squares, every supersingular entry satisfying
the abelian condition occurs as a Jacobian except $\Phi_4\Phi_8$ at $q=4$. Over nonsquares in characteristic
two the sole supersingular exception is $1+z^2+z^4+z^6$ at $q=2$.
\end{theorem}
\begin{proof}
The only polygon beyond Theorem~\ref{half} and the supersingular case
has slopes $1/3,2/3$ three times each, by denominator multiplicity.
Theorem~\ref{two} excludes it. The block enumeration gives the displayed
list. For squares the factor-degree test above gives the third column.
In particular at order 14 the center is $\Q(\zeta_7)$, with even
unramified degree at precisely the nonsquares modulo seven, and degree
six at seven. The nonsquare cases have monic polynomials
$(X^2+q)(X^4-qX^2+q^2)$ and $(X^2+q)(X^4+q^2)$.
The mixed case has the abelian criterion of Theorem~\ref{honda} with
modulus eight.

Apply Nart--Ritzenthaler \cite[Theorems~4.2--4.4]{nr} in characteristic
two. For squares $\Phi_{14}$ is already excluded by the local degree.
The simple cases $\Phi_9,\Phi_{18}$ occur, and the only excluded
elliptic times simple surface on the list is $(X^2+4)(X^4+16)$ at $q=4$.
For nonsquares the first quartic above is irreducible because $3q$ is
not a square. The product is permitted. The other product has three
elliptic traces $0,\pm\sqrt{2q}$ and is excluded exactly at $q=2$.
\end{proof}

\begin{corollary}
Over $\F_2$ the only sharp genus-three polynomials are $X^6-X^5-4X+8$
and $X^6+8$. Respective models are $y^2+y=x^5+x+x^{-1}$ and $y^4+y=x^3$.
\end{corollary}
\begin{proof}
The Artin--Schreier cover has poles of orders five and one, so its
different has degree eight and the genus is three. The plane quartic is
smooth since the affine $y$-derivative is one and at infinity $[1:0:0]$
the derivative in the homogenizing variable is nonzero. Enumeration over
$\F_2,\F_4,\F_8$ gives $(2,4,8)$ and $(3,5,9)$, respectively. Newton
identities and reciprocity give the polynomials. Theorem~\ref{three}
excludes all others.
\end{proof}

\par\penalty-400\relax
\begin{theorem}[Supersingular genus four]\label{four}
Let
\[
 E=\{\Phi_5\Phi_{10},\ \Phi_3\Phi_6\Phi_{12},\
             \Phi_{16},\ \Phi_{24},\ \Phi_{20}\}.
\]
A supersingular genus-four curve is sharp precisely for $P\in E$ or one
of the following extra cases.
\begin{align*}
 q\text{ square}\quad &\Phi_4\Phi_6\Phi_{12},\quad\Phi_6\Phi_{18},
                              \quad\Phi_{15},\\
 q=2\quad &(1+z^4)(1-\sqrt2 z+z^2-\sqrt2 z^3+z^4).
\end{align*}
\end{theorem}
\begin{proof}
For the even candidates the tuples $(p_1,p_2,p_3,p_4)$ obtained in
Section~\ref{enum} are
\[
 (0,1,0,1),\ (0,0,0,1),\ (0,0,0,0),\ (0,0,0,-1),\ (0,-1,0,1).
\]
The extras are $(-1,1,0,0),(-1,1,-1,1),(-1,0,1,-1)$ for squares
and $(-\sqrt2,1,-\sqrt2,2)$ over $\F_2$. Reflecting the coefficients
and multiplying out gives the assertion.
\end{proof}

For square fields the five entries of $E$ have abelian realization
precisely for $p\not\equiv1$ modulo $5,3,16,24,20$, respectively.
The three extras require, in order, $p\not\equiv1$ modulo both 3 and 4,
$p\not\equiv1\bmod3$, and $p\not\equiv1\bmod15$. These follow by
checking the local degree for each factor. Nonsquare candidates all pass
the abelian test. We do not assert general genus-four Jacobian realization.

\section{Explicit supersingular families}\label{families}

Write $q=s^2$ with $s=s_0^f$ and $A$ a generator of $\F_q^\times$.
We use the following standard construction. The Hermitian curve
$V^{s_0+1}=U^{s_0+1}+1$ is maximal over $\F_{s_0^2}$. Any smooth curve
it covers has all Frobenius eigenvalues $-s_0$, by pullback on first
cohomology. Frobenius is semisimple there, so over $\F_q$ it is the
scalar $(-s_0)^f$. A twist defined by scaling coordinates then multiplies
this scalar by the eigenvalues of the associated automorphism or their
inverses. The multisets below are invariant under inversion. The differential
computations may be made in characteristic zero and transported to
prime-to-$p$ cohomology by smooth proper base change. Indeed all the
Kummer covers used in these computations are tame with disjoint branch sections
after adjoining the relevant roots of unity.

\begin{theorem}\label{cover}
Let $n,k\ge2$, $(n,k+1)=1$ and $D=nk\mid s_0+1$. The smooth model of
\[
 y^n=Ax^{k+1}+x
\]
has genus $k(n-1)/2$ and is sharp. Over the extension of degree $m$ its
limsup is one if $(m,D)=1$ and infinite otherwise. For $n=2,k=2g$ the
same conclusion holds also when $s_0\equiv 2g+1\bmod 4g$.
\end{theorem}
\begin{proof}
The right side has distinct roots since $p\nmid k$, and infinity is
totally ramified. Riemann--Hurwitz gives the genus. At $A=1$ the curve
is covered by $v^D=u^D+1$ via $(x,y)=(u^n,uv^k)$, hence by the
Hermitian curve. For the extra hyperelliptic class use
Tafazolian--Torres \cite[Proposition~4.3]{tt}. In each case $D\mid q-1$.
Choosing $\lambda^D=A$, the map $(x,y)\mapsto(\lambda^nx,\lambda y)$
identifies the twist with the untwisted model, and
$\zeta=\lambda^{q-1}=A^{(q-1)/D}$ is primitive of order $D$.

The automorphism $(x,y)\mapsto(\zeta^nx,\zeta y)$ acts on
$x^{i-1}dx/y^j$ by $\zeta^{ni-j}$. Regularity at the finite branch points
and at infinity gives the differential basis
$1\le i\le k$, $1\le j<n$, $ni<(k+1)j$. Indeed the order at infinity is
$(k+1)j-ni-1$ and the admitted forms are independent by their distinct
weights. The involution $(i,j)\mapsto(k+1-i,n-j)$ gives the conjugate half,
with no equality on the boundary. The exponents thus run through all
residues modulo $D$ not divisible by $n$. For $\epsilon=(-1)^f$ this gives
\[
 P(z)=\frac{1-(\epsilon z)^D}{1-(\epsilon z)^k}.
\]
Its reciprocal has nonzero terms at indices $0,k$ modulo $D$, separated
by zeros since $k\ge2$. Coprime powers permute the exponents and only
change the scalar sign. For a noncoprime power the image contains at
most $D/2$ elements, fewer than $D-k$ when $n>2$. When $n=2$, $k$ is
even, so $(m,D)>1$ implies $(m,k)>1$ and the odd residues collide.
Apply Theorems~\ref{return} and \ref{blocks}.
\end{proof}

\begin{theorem}\label{odd}
Let $h=2g+1$ and let $s_0$ be odd with $h\mid s_0+1$.
Take $y^2=Ax^h+1$ for odd $f$ and its quadratic twist for even $f$.
Over the extension of degree $m$ the limsup is
\[
 \begin{cases}
  1 &(m,h)=1,\ m\text{ odd},\\
  1+s^{-m}&(m,h)=1,\ m\text{ even},\\
  \infty&(m,h)>1 .
 \end{cases}
\]
\end{theorem}
\begin{proof}
The untwisted model with $A=1$ is maximal over $\F_{s_0^2}$
\cite[Proposition~3.1]{tt}. Scaling $x$ by an $h$th root of $A$
gives the automorphism with differential weights $1,\ldots,g$ modulo
$h$. Together with their negatives these are all nonzero residues.
The prescribed sign gives normalized roots $-\zeta_h^j$, $1\le j<h$.
Coprime odd powers give the reciprocal $(1+z)/(1+z^h)$ with equal
adjacent signs, and coprime even powers give $(1-z)/(1-z^h)$ with
opposite adjacent signs. Formula~\eqref{maximum} gives the first two
values. Noncoprime powers identify two nonzero residues.
\end{proof}

Taking $s_0$ prime in the class $-1$ modulo $4g$ or $2g+1$, respectively,
gives infinitely many fields in every genus by Dirichlet's theorem.
We record two further realizations, including a wild analogue of
Theorem~\ref{odd}.
\begin{proposition}
Let $p$ be an odd prime, $q=p^{2b}$, $s=p^b$, and $g=(p-1)/2$.
Take $A\in\mathbf F_q$ of nonzero absolute trace. One of the two quadratic
twists of
\[
 y^2=x^p-x+A
\]
has normalized polynomial $\Phi_{2p}=(1+z^p)/(1+z)$. Over the extension of
degree $m$ its normalized limsup is infinite for $p\mid m$, is one for
odd $m$ prime to $p$, and is $1+s^{-m}$ for even $m$ prime to $p$.
In particular this realizes $\Phi_{14}$ over every square field of
characteristic seven.
\end{proposition}

\begin{proof}
Let $D$ be the curve with $A=0$. Over $\mathbf F_{p^2}$ each nonzero value
$u=x^p-x$ satisfies $u^{p-1}=-1$, so its quadratic character is
$(-1)^{(p+1)/2}$. Hence
\[
 \#D(\mathbf F_{p^2})=p^2+1+(-1)^{(p+1)/2}p(p-1).
\]
All $p-1$ eigenvalues over $\mathbf F_q$ therefore equal
$\epsilon s$ with $\epsilon=(-(-1)^{(p+1)/2})^b$.
Over $K=\mathbf F_{q^m}$ let $S_c$ be the sum of the quadratic character
over the elements of absolute trace $c\in\mathbf F_p$. The map
$x\mapsto x^p-x$ is $p$-to-one onto the trace-zero hyperplane, so
$pS_0=-(p-1)(\epsilon s)^m$. Since $\mathbf F_p^*$ consists of squares
in $K$, all $S_c$ for $c\ne0$ agree. Their sum with $S_0$ is zero.
The character sum for the translated polynomial thus equals
$-(p-1)(\epsilon s)^m$ when $p\mid m$ and $(\epsilon s)^m$ otherwise.
These give precisely the power sums of the eigenvalues
$\epsilon s\zeta_p^j$, $1\le j\le p-1$, after taking the sign prescribed
by the point-count formula. If $\epsilon=1$, twist by a nonsquare to
make the sign negative. The claimed extension law now follows by the
two reciprocal blocks $(1\pm z)/(1\pm z^p)$.
\end{proof}

\begin{proposition}
Suppose $3\le n<d$, $(n,d)=1$, $nd\mid s_0+1$ with $s_0$ a prime power.
Set $q=s_0^{4b}$ with $b\ge1$ and let $A$ generate $\mathbf F_q^*$.
The smooth model of $A y^n=A x^d+1$ has genus $(n-1)(d-1)/2$ and
normalized polynomial
\[
 P(z)=\frac{(1-z^{nd})(1-z)}{(1-z^n)(1-z^d)}.
\]
Its limsup is one on extensions of degree prime to $nd$ and infinite
otherwise. In particular $(n,d)=(3,5)$ produces $\Phi_{15}$ in genus four.
\end{proposition}
\begin{proof}
The untwisted curve $Y^n=X^d+1$ is covered by the Hermitian curve
$V^{s_0+1}=U^{s_0+1}+1$. It is maximal over $\mathbf F_{s_0^2}$,
so the scalar Frobenius over $\mathbf F_q$ is positive. The substitutions
$Y=A^{1/n}y$, $X=A^{1/d}x$ give the twist by primitive roots in both
coordinates. The automorphism on differentials $X^{i-1}dX/Y^j$ has
weights $\zeta_d^i\zeta_n^{-j}$, where $1\le i<d$, $1\le j<n$,
$ni<dj$. The complementary indices $(d-i,n-j)$ give the conjugates.
This accounts for all $2g$ eigenvalues by tame good reduction and
smooth proper base change. The products are distinct by coprimality,
and omitting zero indices yields the displayed quotient. The reciprocal is
\[
 \frac{(1+z+\cdots+z^{n-1})(1-z^d)}{1-z^{nd}}.
\]
The positive and negative runs are separated by zeros, including at the
cyclic boundary. Coprime powers permute the products, whereas any power
sharing a prime factor with $nd$ identifies two nonzero indices in at
least one coordinate since $n,d>2$.
\end{proof}

\begin{remark}
For any distinct primes $n<d$, the two preceding laws combine into a
test for every curve with $P=\Phi_{nd}$. The limsup equals one if
$\gcd(m,nd)=1$. Otherwise it is infinite, except that for $n=2$ and
$d\nmid m$ it equals $1+s^{-m}$. Indeed for odd $n$ the product above
is $\Phi_{nd}$, while $\Phi_{2d}=(1+z^d)/(1+z)$.
\end{remark}

\section{Examples and a hyperelliptic nonexistence result}\label{models}

For $g\ge2$ Newton's identities give the equivalence
\begin{equation}\label{counts}
 F=\ext \quad\Longleftrightarrow\quad
 \#C(\F_{q^m})=q^m\quad(1\le m\le g).
\end{equation}
Indeed these counts say that the first $g$ power sums equal one.
Successive Newton identities give $1,-1,0,\ldots,0$ as the leading
coefficient string through the middle. Reciprocity determines the rest.
This test also explains why a search can reject most models after a few
small extensions.

\subsection{Binary models}
For the following rows take the smooth completion of
\[
 y^2+y=x^{-1}+\sum_{j\in J}x^j \quad\text{over }\F_2.
\]
The two poles have odd orders $1,2g-1$. Their different exponents are
$2,2g$, giving genus $g$. The final column is an extra check beyond
\eqref{counts}.
\begin{center}\smalltable
\begin{tabular}{rllr}
\toprule
$g$&$J$&Counts through degree $g$&Degree $g+1$\\
\midrule
2&$\{0,3\}$&$2,4$&2\\
3&$\{1,5\}$&$2,4,8$&16\\
5&$\{3,9\}$&$2,4,\ldots,32$&64\\
9&$\{5,17\}$&$2,4,\ldots,512$&1024\\
11&$\{7,9,13,17,19,21\}$&$2,4,\ldots,2048$&4096\\
\bottomrule
\end{tabular}
\end{center}
For each $m$ the two ramified points contribute two, and each nonzero
$x$ gives two solutions precisely when the right side has absolute trace zero.
The program \texttt{binary.py} searches by these trace linear forms.
An independent count in \texttt{direct.py} constructs the image of
$y\mapsto y^2+y$ in a polynomial quotient, verifying every nonzero
element has an inverse there. Both methods give the indicated counts
through degree $g$. In particular the rows of genera nine and eleven
are sharp curves with $p$-rank one.

\subsection{Odd fields and the census}
For $p=3,5,7$, genus-two examples have right sides
$x^5+x^2-1$, $x^5+x^2+1$, $x^5+3x+2$, respectively, in $y^2=f(x)$.
For higher genera take $f=x^{2g+1}+\sum_{i=0}^{2g}c_i x^i$.
Each row gives a squarefree $f$ satisfying \eqref{counts}. The last two
columns count all monic polynomials over the indicated field passing
the first $g$ character tests and then passing squarefreeness as well.
These are counts of models, with no quotient by isomorphism.
\begin{center}\smalltable
\begin{tabular}{cc lrr}
\toprule
$p$&$g$&$(c_0,\ldots,c_{2g})$&After tests&Smooth\\
\midrule
3&3&$(1,1,2,2,0,2,2)$&24&3\\
5&3&$(0,1,1,1,1,0,3)$&210&80\\
7&3&$(1,0,3,1,3,1,5)$&1,281&210\\
3&4&$(1,2,1,0,0,0,0,0,0)$&42&6\\
5&4&$(0,1,0,2,1,1,4,3,4)$&670&110\\
3&5&$(1,0,0,2,0,0,0,0,0,0,1)$&105&6\\
3&6&$(1,1,2,2,1,2,0,1,1,0,0,2,0)$&138&6\\
3&7&$(1,0,1,2,0,0,1,0,1,2,0,0,2,1,2)$&210&3\\
3&8&$(1,0,2,1,0,1,2,0,1,2,0,0,0,0,2,1,0)$&189&3\\
\bottomrule
\end{tabular}
\end{center}
The program \texttt{models.py} enumerates coefficients and retains a
polynomial at step $m$ exactly if
$\sum_{x\in\F_{p^m}}\chi_m(f(x))=-1$, where $\chi_m$ is the quadratic
character extended by zero. Only after the gcd test do we interpret the
sums as counts on smooth models. For $p\nmid 2g+1$, translation
sets $c_{2g}$ uniquely to zero and multiplies the normalized count by $p$.
The field implementation checks that powers of a generating residue run
through all nonzero elements. The search uses Frobenius orbits, with
direct enumeration for the final smooth representatives. In particular
there is a mixed sharp curve over $\F_3$ in every genus from two through
eight. The genus-eight polynomial is reducible, so LI is unnecessary.

\begin{proposition}
No hyperelliptic curve of genus nine over $\mathbb F_3$ has Frobenius
polynomial $X^{18}-X^{17}-3^8X+3^9$.
\end{proposition}
\begin{proof}
Such a curve would have exactly three rational points. Its hyperelliptic
involution is unique and hence defined over $\mathbb F_3$. As it permutes
an odd set of rational points, it fixes one of them. The genus-zero quotient
has a rational point and is therefore a projective line. Moving the image of
the fixed point to infinity gives an equation $y^2=f(x)$ with $f$ squarefree
of degree $19$. If the leading coefficient is $b$, the substitutions
$x=bX$ and $y=b^{10}Y$ make the equation monic.

The first nine Newton sums are one. Thus the quadratic character sum must
equal $-1$ over each of $\mathbb F_{3^m}$ for $1\le m\le9$.
Translation sets the coefficient of $X^{18}$ uniquely to zero.
The exhaustive computation in \texttt{models.py} with option
\texttt{--extended} tests all $3^{18}$ normalized tuples.
After multiplication by three, the successive numbers of surviving
monic polynomials are
\[
258280326,\quad 44641044,\quad 9447006,\quad 1267992,\quad
139431,\quad 13620,\quad 3978,\quad 336,\quad 330 .
\]
Every final survivor has a nonconstant common divisor with its derivative.
This excludes all hyperelliptic models, leaving the nonhyperelliptic
realization problem open.
\end{proof}

\smallskip\noindent\emph{A question on extensions.}
Can a nonsupersingular curve of genus at least two be sharp in two
different extension degrees? By Theorems~\ref{two} and~\ref{unique}, a counterexample
to uniqueness would require at least three distinct slopes, including
one outside $\{0,\frac12,1\}$. Theorem~\ref{finite} bounds the number
of degrees but leaves this question open.

\section*{Verification and methodology}
The Lean 4.37.1 project constructs places for a finite separable
extension of $k(X)$ over a finite field $k$, using the integral closures
of $k[X]$ and the valuation ring at infinity. It proves finiteness of
residue fields. Given a signed divisor of degree one and the point exact
sequence with duality, it obtains the constant field, Riemann--Roch,
the product formula, class group finiteness, rationality, reciprocity and
the Euler product. It proves the lower bound, the cutoff and point-count
tests, the energy identity and the gap under LI.

Lean constructs a normalized valuation and a complex embedding, proves
the slope pattern of $\ext$, the factor table, stationarity and the
mixed classification including all fourteen mass exclusions. The uniform
bounds of Theorem~\ref{obstruction} use slope multiplicity divisibility,
and Theorem~\ref{two} uses $g\lambda\in\Z$. Modeling constant extensions
by splitting closed-point orbits gives Theorems~\ref{unique} and~\ref{finite}
and the density alternative without assuming the Weil root bound. Other
files verify the block tests, density formula, integer catalogues and
extension laws in Section~\ref{families} from the indicated spectra or counts.

This is a partial formalization. It leaves open the passage from a smooth
projective curve to these hypotheses and the identification of geometric
base change with the orbit model. It does not prove the general Weil,
Honda--Tate or Jacobian realization theorems. Parts of the local realization
test, the geometric families and the model searches remain outside Lean.
The ancillary guide records the precise scope and reproduction commands.

\smallskip\noindent\emph{AI assistance.}
The initial manuscript was developed with OpenAI language models for
mathematical derivations, proof checking, literature searches, programming
and drafting. In this revision OpenAI Codex (GPT-6) was used for a further
literature review, corrections, additional results and proofs, exact
computations, Lean formalization and exposition. The checks described here
do not constitute independent peer review.

\end{document}